%% file: VII.tex
\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}

\providecommand{\paragraph}[1]{\par\smallskip\noindent\textbf{#1}\enspace}

\allowdisplaybreaks[1]
\tikzset{base/.style={rectangle,rounded corners=2pt,draw=black!70,align=center,minimum height=12mm,text width=40mm,inner sep=2pt,font=\footnotesize},
ext/.style={base,dashed,draw=citeblue,fill=citeblue!3},
main/.style={base,fill=black!7,line width=0.9pt},
arr/.style={-{Stealth[length=1.6mm]},semithick,draw=black!75}}
\title[Trinomial covers and geometric two-isogenies]{Trinomial K3 covers, quadratic descent and the geometric two-isogeny of six lines}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\email{sapinedamoscience@gmail.com}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\date{28 December 2026. Research manuscript (R10)}
\subjclass[2020]{Primary 14J28. Secondary 14J27, 14G35, 11G25, 81T30}
\keywords{K3 surface, six lines, genus-one fibration, geometric isogeny, Narain moduli, trinomial period}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\NS}{\operatorname{NS}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\PP}{\mathbb P}
\begin{document}
\raggedbottom
\begin{abstract}
The even inversions of three trinomial factors give three towers of
quadratic maps to the same six-line double plane. For each natural
pencil in the very general case the two other intermediate surfaces
represent independent classes in a group of eight marked torsors.
We compute the pullback indices along a degree-eight map to the
Clingher--Doran family, identify the common conic locus and calculate
the alternate elliptic fibres on the seven trinomial curves and at N16.
A primitive embedding test separates a period correspondence from a
lattice marking. Under a specified integral marking the test fails for
one tenth of the ordered constant-phase parameters asymptotically.
\end{abstract}
\maketitle
\enlargethispage{2pt}
\tableofcontents
\section{Introduction}
The three-factor series of \cite{SL} leads to the surface
\begin{equation}\label{torus}
 S\colon\quad z\prod_{i=1}^3 x_i=1,\qquad x_i=t_i+b_i+c_i/t_i .
\end{equation}
Work over $\C$. Surface letters refer to smooth minimal models.
Set $a_i^\pm=b_i\pm2\sqrt{c_i}$ and impose
\begin{equation}\label{open}
 z\prod_i c_i\ne0,\qquad z\prod_i a_i^{\epsilon_i}\ne1
 \quad(\epsilon_i\in\{+,-\}),\qquad
 \#\{i:a_i^+a_i^-=0\}\le1 .
\end{equation}
Write $\iota_i$ for $t_i\mapsto c_i/t_i$. Let $Z_k$ be the quotient by
$\iota_i\iota_j$, where $\{i,j,k\}=\{1,2,3\}$, and $Y$ the quotient by
all even products. The degree-four map to $Y$ occurs in
\cite[Proposition~4.2]{II}. We give a symmetric construction and study
the intermediate maps. Clingher and Doran \cite{CD} and Clingher,
Malmendier and Shaska \cite{CMS} attach a partner $X$ to the six-line
model $Y$. Clingher and Malmendier \cite[Propositions~5.10 and
5.12]{CM} already give the six-line base change with twelve $I_2$
fibres and related Nikulin quotients. We study all three choices of
pencil simultaneously and identify the torsors obtained when the
choice changes.

Let $T(V)=\NS(V)^\perp$ in integral second cohomology and
$D(V)=|\det T(V)|$. Use $H$ for the integral hyperbolic plane,
$M=H\oplus E_7(-1)^2$ and $L=H^2\oplus\langle-2,-2\rangle$.
Exponentiation of a lattice denotes orthogonal sum.

\subsection*{Main results}
\begin{introtheorem}[Three towers]\label{A}
For \eqref{open}, each map
\[
 S\dashrightarrow Z_k\dashrightarrow Y
\]
has degree two and is a symplectic quotient. For very general parameters
the alternate fibration of \cite{CMS} supplies a further degree-two
map $Y\dashrightarrow X$. In the order $S,Z_k,Y,X$ the determinants
and the indices of the three consecutive pullbacks on $T$ are
\[
 (64,256,64,4),\qquad (16,4,2).
\]
The composite pullback has index $128$.
\end{introtheorem}
\begin{introtheorem}[Changing the pencil]\label{B}
Assume the parameters are very general. Fix $k$ and use the base
$s=x_ix_j$. Let $E/\C(s)$ be the elliptic curve $x_ix_j=s$ in
$t_i,t_j$ with a base point of the pencil as origin. Write $W$ for
its quadratic twist by $\C(t_k)/\C(s)$. Then
\[
 \ker\big(H^1(\C(s),W)\longrightarrow H^1(\C(t_k),W)\big)
 \simeq(\Z/2)^3.
\]
The generic fibres of $Z_i$ and $Z_j$ over $s$ represent independent
elements of this kernel. Every nonzero element has period and index
two and admits a K3 model. The surface $Z_k$ is Jacobian elliptic
over $t_k$.
\end{introtheorem}
\begin{introcorollary}[The conic and N16]\label{C}
Under \eqref{open}, the six lines of $Y$ are tangent to a smooth conic
exactly when
\[
 \Lambda=z^2\prod_i(b_i^2-4c_i)=1.
\]
At N16, with $(b_i,c_i)=(2,49),(24,294),(24,294)$ and
$z=-1/60000$, one has $\Lambda=-12/625$. In an explicit scale the
Satake sextic and the alternate fibres of $X$ are
\[
 (t-34)(t+8)^3(t^2+10t-191),\qquad
 I_8^*+I_3+2I_2+3I_1 .
\]
\end{introcorollary}
The proof of Theorem~\ref{A} ends in Section~\ref{sec:partner}.
Theorem~\ref{B} is proved in Section~\ref{sec:torsors}, and
Corollary~\ref{C} in Section~\ref{sec:fibres}. Section~\ref{sec:emb}
gives an independent test for $M$ on the source.
Section~\ref{sec:matching} puts all fifteen matchings of a general
six-line configuration on a single diagonal cover. For $n\ge4$,
Theorem~\ref{thm:cycle} recovers the unique matching on the cyclic
$2n$-hyperplane locus.
The geometric applications of the embedding test specify the inputs from
\cite{III}. Theorems~\ref{A} and~\ref{B} and Corollary~\ref{C}
are independent of its integral period normalization.

\section{Proof strategy and dependencies}
\begin{center}
\begin{tikzpicture}[every node/.style={align=center}]
\node[base] (a) at (0,0) {Even inversions\\Section~\ref{sec:cover}};
\node[ext] (ss) at (5,0) {Elliptic surfaces\\\cite{SS}};
\node[ext] (c) at (10,0) {Six-line theory\\\cite{CD,CMS,CM}};
\node[base] (b) at (0,-2) {Two pencils\\Section~\ref{sec:elliptic}};
\node[base] (d) at (5,-2) {Descent and heights\\Section~\ref{sec:elliptic}};
\node[base] (e) at (10,-2) {Partner and sextic\\Section~\ref{sec:partner}};
\node[main] (g) at (0,-4) {Theorem~\ref{B}\\Section~\ref{sec:torsors}};
\node[main] (f) at (5,-4) {Theorem~\ref{A}\\pullback indices};
\node[main] (h) at (10,-4) {Corollary~\ref{C}\\Section~\ref{sec:fibres}};
\node[ext] (i) at (0,-6) {Lattice embedding\\\cite{NikEmbed}};
\node[base] (j) at (5,-6) {Intrinsic criterion\\Theorem~\ref{thm:embtest}};
\node[ext] (k) at (10,-6) {Lattice input for\\applications \cite{III}};
\node[base] (l) at (5,-8) {Marking applications\\Section~\ref{sec:emb}};
\foreach \i/\j in {a/b,b/d,ss/d,c/e,b/g,d/g,d/f,e/f,e/h,i/j,j/l,k/l}
\draw[arr] (\i)--(\j);
\end{tikzpicture}
\end{center}
Dashed boxes identify external or companion inputs. Thick borders
mark the principal conclusions. The last two rows describe a separate
question about the source. The determinant computation also uses the
very general six-line Picard number from \cite{CMS}. The specialization
in the right column uses simultaneous resolution and Torelli as
explained in Section~\ref{sec:partner}. The final diagonal-cover argument uses only Section~\ref{sec:cover}, the frame construction and linear algebra.

\section{Even inversions and the period}\label{sec:cover}
For $T_n(b,c)=[t^n](t^2+bt+c)^n$ the formal period at $z=0$ is
the constant term in three independent variables of
$(1-zx_1x_2x_3)^{-1}$. Assume after permutation that
$a_i^+a_i^-\ne0$ for $i=1,2$. Write $P_i=t_i^2+b_i t_i+c_i$,
$U=t_1t_2$ and $V=P_1P_2$. Eliminating $t_3$ gives
\[
 w^2=(U-za_3^+V)(U-za_3^-V),\qquad
 w=zV(t_3-c_3/t_3).
\]
Homogenize $U,V$ in bidegree $(2,2)$. Their pencil has eight
transverse base points, obtained by intersecting a zero of a
homogenized $t_i$ with a zero of the other $P_j$. A nonzero finite
branch member away from them could be singular only if both
$t_i^2=c_i$ by logarithmic differentiation. This contradicts
\eqref{open}. A member $U=0$ contributes four ordinary nodes.
The two branch members meet transversely at the base points. On
blowing up all branch nodes the branch class becomes twice the
anticanonical class. The double-cover formula and Serre duality on
the rational base give $K_S=0$ and $H^1(S,\mathcal O_S)=0$.

The form $\omega=dt_1\wedge dt_2/w$ is the canonical generator.
At a node the substitution $(x,y)=(u,uv)$ cancels the exceptional
factor in numerator and denominator. The constant term in $t_3$
is $U/w$ on the branch tending to one, by the binomial series.
For small $|z|$, uniform convergence on the unit torus gives
\[
 \sum_{n\ge0}z^n\prod_i T_n(b_i,c_i)=
 (2\pi i)^{-2}\int_{\Gamma_z}\omega ,
\]
where $\Gamma_z$ is the corresponding lift of the two unit circles.
This fixes the form without imposing any real continuation convention.

Set $\delta_i=t_i-c_i/t_i$, so
$\delta_i^2=D_i=(x_i-b_i)^2-4c_i$. Over $K_0=\C(x_1,x_2)$,
with $x_3=1/(zx_1x_2)$, the three square classes are independent.
Indeed a nonzero finite root of each $D_i$ gives a prime divisor on
the torus unique to that factor and of multiplicity one. Thus
\begin{equation}\label{fields}
 \C(S)=K_0(\delta_1,\delta_2,\delta_3),\quad
 \C(Z_k)=K_0(\delta_k,\delta_i\delta_j),\quad
 \C(Y)=K_0(\delta_1\delta_2\delta_3).
\end{equation}
The even sign changes preserve $\omega$ since
\[
 \omega=\frac{x_3\,dx_1\wedge dx_2}{\delta_1\delta_2\delta_3}.
\]
Every birational automorphism is regular by minimality of the smooth
K3 model. A nonidentity symplectic involution has only isolated fixed
points with differential $-I$ by local linearization. Their quotient
singularities are $A_1$. The form extends without zeros on resolution
and irregularity stays zero by pullback of one-forms. Thus both
successive quotients are K3 surfaces. Each involution has eight fixed
points by the topological Euler formula
$24=(24+r)/2+r$, where $r$ denotes the number of fixed points.

Write $d_1d_2d_3=z$ and $x_i=U_i/(d_i U_{i+1})$ in cyclic
projective coordinates. Removing square factors in \eqref{fields}
displays $Y$ as the plane double cover branched along
\begin{equation}\label{six}
 U_i-d_i a_i^\pm U_{i+1}=0\quad(1\le i\le3).
\end{equation}
A triple involving all pairs would violate \eqref{open}. A triple
involving two members of one pair occurs precisely at the adjacent
vertex when a coefficient vanishes. Its cover has a $D_4$ point.

For any generically finite map $f$ of smooth complex K3 surfaces of
degree $m$, resolution of the graph gives an integral injection
$f^*:T(\mathrm{target})(m)\hookrightarrow T(\mathrm{source})$.
Indeed all classes from exceptional curves are algebraic, the
projection formula gives orthogonality to divisors, and the pairing
is multiplied by $m$. The rational orthogonal complement of the image
inside the transcendental part vanishes by the Lefschetz $(1,1)$
theorem since the holomorphic and antiholomorphic lines belong to
the image after complexification. In particular Picard numbers agree.
The integral transpose correspondence $f_*$ also preserves the
transcendental lattices by orthogonality to divisors. Since
$f_*f^*=m$ and the ranks agree, $f^*f_*=m$ on the source lattice.
In particular the pullback cokernel is killed by $m$.

\section{The elliptic pencils and their discriminants}\label{sec:elliptic}
Assume in this section that all $a_\ell^\pm$ are nonzero
and the four products $a_i^\epsilon a_j^{\epsilon'}$ are distinct.
Let $K=\C(s)$ and $K'=\C(t_k)$ where $s=1/(zx_k)$. The quadratic
extension is ramified at the two smooth values $s=1/(za_k^\pm)$
of the following pencil. The generic curve $E$ over $K$ has equations
\begin{equation}\label{EE}
 y^2=(x-a_i^+)(x-a_i^-),\qquad
 h^2=(s-a_j^+x)(s-a_j^-x),\qquad x=x_i,\ y=\delta_i,\ h=x\delta_j .
\end{equation}
Choose a point over $x=0$ as origin. Riemann--Hurwitz for the
biquadratic cover with four distinct branch points gives genus one.
Changing both signs is fixed-point free, hence translation by a
nonzero rational two-torsion point $T$. Its quotient $E'$ has the
quartic equation obtained by taking the product in \eqref{EE}. Take
the image of the origin as origin when using the quotient isogeny.
The fibration on $S$ over $t_k$ is the base change of $E$ and that
on $Z_k$ is the base change of $E'$.

The rational surface of $E$ results from blowing up the eight base
points in the pencil $P_i P_j=s t_i t_j$. Its fibres at zero and
infinity are the two square grids of type $I_4$. The four critical
products give single ordinary nodes by the nondegenerate diagonal
Hessian. A reducible $(2,2)$ member with a single node is impossible
since any two complementary nonzero effective bidegrees have
intersection at least two. Thus these fibres are $I_1$.
The branch sections of the quartic for $E'$ on $\PP^1_s\times\PP^1_x$
consist of two constants and $x=s/a_j^\pm$. They meet transversely
in six pairs, over the four products and over zero and infinity.
Each collision gives a nodal double cover with an $A_1$ point on
the total space, locally $v^2=u(u-s')$ up to a unit. Resolution
gives $I_2$. The four sections together have bidegree $(2,4)$,
so the homogeneous double cover has no extra vertical twist. Its
resolution is rational, also seen by viewing its equation over
$\C(x)$ as a conic in $s,yh$ with a point at $s=a_j^+ x$.

\begin{lemma}\label{descent}
For a rational elliptic surface $R$ with a section, make a quadratic
base change of $\PP^1$ branched at two smooth fibres. Let $V$ be
the resulting surface and put $b=\rk E_R(K)$ for the generic curve.
If the rank over the new base is still $b$, all sections descend
and
\[
 D(V)=2^b\,|\det \mathcal R|,
\]
where $\mathcal R$ is the root lattice of the reducible fibres of $R$.
\end{lemma}
\begin{proof}
The base change is K3 by the canonical bundle formula and
$\chi(\mathcal O_V)=2$, since the discriminant degree doubles
\cite[\S\S6,8]{SS}. For a section $P$ and the nontrivial deck
transformation $\sigma$, $\sigma P-P$ is torsion by rank equality.
It specializes to zero at either ramified good fibre. Torsion in
characteristic zero specializes injectively at good reduction by
the finite \'etale torsion scheme. Hence $\sigma P=P$.
Heights double by \cite[Proposition~11.14]{SS}. Apply
\cite[(22)]{SS} to $R$ and $V$. The rational surface has unimodular
N\'eron--Severi lattice, the trivial lattice determinant changes
from $|\det\mathcal R|$ to its square, and the torsion order stays
fixed. The free height determinant gains a factor $2^b$. This proves
the formula using unimodularity of K3 cohomology.
\end{proof}

In the very general case $Y$ has Picard number sixteen by
\cite[Proposition~3.2]{CMS}. Indeed the intersections within
three labelled pairs in a general arrangement are noncollinear.
Placing them at the vertices gives \eqref{six}, since two distinct
nonzero coefficients in a pair are realized by choosing their
average and one sixteenth of the square of their difference for
$b_i,c_i$, with $z=d_i=1$. The parameter map is therefore dominant.
By \cite[Corollary~6.13]{SS}, both rational elliptic surfaces have
rank $10-2-6=2$, and both base changes have rank $16-2-12=2$.
Consequently the lemma gives
\begin{equation}\label{dets}
 D(S)=4\cdot4^2=64,\qquad D(Z_k)=4\cdot2^6=256.
\end{equation}
The twelve $I_2$ fibres of $Z_k$ agree with the known base change
in \cite[Proposition~5.12]{CM}. Over $s$ the equation of $Y$ in
\eqref{fields} twists the quartic by $D_k$. The hyperelliptic involution
is negation with a branch section as origin, so the base change
undoes this twist. This is the pencil of lines through the vertex of
the $k$th pair in \eqref{six}.

\section{Marked genus-one torsors}\label{sec:torsors}
We keep the pencil over $K$. The twist $W$ is the generic curve
with descent action $-\sigma$ on $E(K')$. Its degree-two isogeny to
the twist of $E'$ is induced by the translation quotient above.
Here the twists use group negations. Translating the origin of $E'$
to a rational branch point identifies the target with the Jacobian
of $Y$ over $s$.

\begin{proposition}\label{norm}
For any elliptic curve $E/K$ and separable quadratic extension
$K'/K$ with automorphism $\sigma$, and for the twist $W$ just
described, one has
\[
 \ker\big(H^1(K,W)\to H^1(K',W)\big)
 = E(K)/(1+\sigma)E(K').
\]
A representative $P$ corresponds to descent on the curve by
$Q\mapsto P-\sigma Q$.
\end{proposition}
\begin{proof}
Choose a trivialization of a torsor over $K'$. Its descent map is
the twisting action followed by a translation. Squaring shows that
the translation parameter satisfies $P=\sigma P$. Changing the
trivialization by a translation $R$ changes $P$ by $R+\sigma R$.
Conversely each $P$ descends by this formula, with addition of
cocycles corresponding to addition of parameters. This is the
quadratic instance of inflation--restriction.
\end{proof}

For the very general pencil Lemma~\ref{descent} gives $E(K')=E(K)$.
Every nonzero torsion section on the rational surface must meet
component two at both $I_4$ fibres. Indeed the self-height formula
in \cite[\S11.9, Table~4]{SS} requires the sum of the two
contributions $j(4-j)/4$ to be $2+2(P\cdot O)\ge2$.
Each contribution is at most one. Two such distinct sections would
have a nonzero torsion difference meeting both identity components,
which violates the same formula. Hence the torsion is exactly
$\langle T\rangle$, so $E(K)/2E(K)\simeq(\Z/2)^3$.

Each single sign change in \eqref{EE} is a reflection $Q\mapsto P_l-Q$,
$l=i,j$. Indeed it has fixed points and acts by $-1$ on invariant
differentials. Their product gives $P_i-P_j=T$.
Neither has a $K$-rational fixed point. At $x=a_i^\pm$ the required
square root for $h$ has two distinct simple zeros as a function of $s$.
At $x=s/a_j^\pm$ the same is true for $y$. These exhaust the fixed
points by the branch description. Hence $P_i,P_j$ are both nonzero
modulo twice $E(K)$, and they are distinct because $T$ is indivisible
by two. Combining the reflection for $i$ with $\sigma$ produces $Z_j$,
and the other produces $Z_i$, by \eqref{fields}. This proves their
independence as marked torsors. It makes no assertion about abstract
isomorphism of unmarked surfaces.

For any $P\in E(K)$ the map $Q\mapsto P-\sigma Q$ on $S$ is a birational
involution, hence regular. It preserves the holomorphic two-form.
Indeed the base deck transformation changes its sign by
\eqref{fields}, negation on the generic fibre changes its sign and
translation fixes it. The last two assertions follow by writing the
form as a base differential wedged with an invariant fibre
differential. The quotient resolution is K3 as in Section~\ref{sec:cover}.
A nonzero class has period two and splits over $K'$. Its index is
two because the order of a torsor divides every degree of a splitting
field by restriction and corestriction. This proves Theorem~\ref{B}.

\paragraph{A specialization that changes the conclusion.}
If the two factors in the pencil agree up to scale, rescale them
to coincide. The swap of the variables exchanges $Z_i$ and $Z_j$.
Its composition with one inversion squares to the translation $T$
on the generic fibre. The composition is a translation, since an
automorphism whose square is a nonzero translation has linear part
with square one and a reflection has square the identity. Thus $T$
becomes divisible by two. The two classes then coincide in the norm
quotient. This explains the restriction on independence in
Theorem~\ref{B}.

\section{From the quotient to the geometric partner}\label{sec:partner}
The elliptic pencil in Section~\ref{sec:elliptic} is the natural one.
The isogeny to the lattice-polarized partner uses the alternate
pencil of \cite[Theorem~3.6 and (4.25)--(4.32)]{CMS}. We give the
parameters directly in the factors. Write $a,b,c,d,e,f$ in order
for the six scalars $d_i a_i^\pm$. The columns for the lines are
\begin{equation}\label{matrix}
 \begin{pmatrix}1&1&0&0&-e&-f\\-a&-b&1&1&0&0\\0&0&-c&-d&1&1\end{pmatrix}.
\end{equation}
Let $[ijk]$ denote an ordered minor. Form the column
\[
 \mathbf t=([135][246],[125][346],[126][345],
             [134][256],[124][356])^t
\]
and compute the six Satake coordinates $\mathbf r$ by
\[
 \mathbf r=
 \begin{pmatrix}
 2&2&-3&-1&-1\\-1&-1&0&-1&2\\-1&2&0&-1&-1\\
 -1&-1&3&2&2\\-1&-1&0&2&-1\\2&-1&0&-1&-1
 \end{pmatrix}\mathbf t .
\]
These are \cite[(2.1),(2.34)]{CMS}. Changes of projective frame
and column scales multiply the minors' products by a common factor.
For $s_m=\sum r_i^m$ define
\begin{equation}\label{sextic}
 \mathcal S(t)=\prod(t-r_i),\quad B(t)=t^3-\tfrac14s_2t-\tfrac16s_3,
 \quad A(t)=\tfrac14(B(t)^2-\mathcal S(t)).
\end{equation}
The column sums vanish. Newton's identities cancel all terms above
degree two in $A$. We use the convention
\[
 B=t^3-3J_2t-2J_3,\qquad A=J_4t^2-J_5t+J_6.
\]
In particular $J_5=s_2s_3/48-s_5/20$ by the coefficient of $t$
in \eqref{sextic}. This agrees with \cite[(2.31),(2.33),(2.35)]{CMS}.
The coefficient of $s_5$ printed in (2.32) of arXiv version 3 would
give a different answer. Definition \eqref{sextic} fixes the
normalization throughout.

\paragraph{The partner map.}
The alternate equations are
\begin{equation}\label{models}
 X\colon y^2=x(x^2+Bx+A),\qquad
 Y\colon v^2=u(u^2-2Bu+\mathcal S).
\end{equation}
On smooth fibres the maps $X\to Y$ and $Y\to X$ are
\[
 (u,v)=\left(\frac{y^2}{x^2},\frac{y(x^2-A)}{x^2}\right),\qquad
 (x,y)=\left(\frac{v^2}{4u^2},\frac{v(u^2-\mathcal S)}{8u^2}\right).
\]
Substitution uses $(x+A/x)^2-4A=(x-A/x)^2$. In either direction
the first coordinate has two generic inverse values, and the second
recovers the remaining coordinate. The two maps act on the relative
differentials by $du/v\mapsto dx/y$ and $dx/y\mapsto 2du/v$,
respectively. Their composition is duplication by the differential
and the image of the origin. Thus these are the two geometric
isogenies, each with kernel generated by the point $(0,0)$.
The identification of this second equation with the double plane is
the geometric input \cite[Theorem~3.6]{CMS}.

For very general parameters \cite[Proposition~3.2 and Remark~4.8]{CMS}
give $T(Y)=H(2)^2\oplus\langle-2,-2\rangle$ and $T(X)=L$.
For a map $V\dashrightarrow V'$ of degree $m$ with common
transcendental rank $r$, the square of the pullback index is
$m^r D(V')/D(V)$ by Section~\ref{sec:cover}. Inserting
\eqref{dets} and $r=6$ gives the three indices $16,4,2$. Their
product is $128$ since pullbacks compose on the transcendental
spaces by resolving both graphs and discarding exceptional classes.
This concludes Theorem~\ref{A}.

\paragraph{Specialization.}
We will use the same equations when branch lines are concurrent
in one triple or when Satake roots coincide. For precision, suppose
that $A$ is quadratic, $\mathcal S$ is sextic and $\gcd(A,B)=1$.
The Weierstrass surfaces over $\PP^1$ in \eqref{models}, formed
with fundamental bundle $\mathcal O(2)$, have only multiplicative
finite bad fibres and a star fibre at infinity, as checked below.
Their minimal Weierstrass models therefore have only rational double
points \cite[\S4]{SS}. The double plane has only $A_1,D_4$ points
by \eqref{open}. Choose a sufficiently general affine line through
the given coefficients of \eqref{matrix} and take a small disk in
that line. Indeed the cyclic frames dominate the six-line moduli by
Section~\ref{sec:elliptic}. A line chosen through a second, very
general point is contained in none of the countably many proper
algebraic exceptional loci. It therefore meets the isomorphism
locus of \cite[Theorem~3.6]{CMS} in uncountably many points of
every such disk. Both projective
models of $Y$ are flat hypersurface families with at worst ADE
singularities. By simultaneous resolution after finite base change
\cite[Theorem~26]{Greer}, we have smooth K3 families on a disk.
The uncountable set persists under finite base change. After
marking, the period lines agree up to an integral isometry at
each of these points. There are countably
many such isometries. For any fixed one the equality set is analytic,
so one equality must persist over the disk, since a discrete subset
of a disk is countable. Global Torelli in the unpolarized isomorphism
form \cite[Chapter~7]{Huy} gives isomorphic special K3 surfaces.
This argument identifies abstract minimal models and does not
specialize a chosen birational coordinate formula.

\section{The conic, the seven curves and N16}\label{sec:fibres}
A conic in the dual plane evaluated at $e_i-\lambda e_{i+1}$
has value $p_i-q_i\lambda+p_{i+1}\lambda^2$. Vanishing at both
coefficients in pair $i$ forces
\[
 p_i=p_{i+1}d_i^2 a_i^+a_i^-,\qquad
 q_i=p_{i+1}d_i(a_i^++a_i^-).
\]
A nonzero solution exists precisely when $\Lambda=1$. In that
case all six points are distinct and no three collinear by
\eqref{open}, so their conic is nonsingular. Equivalently, the
invariant $R$ of \cite[(2.3)]{CMS}, by direct expansion, is
\[
 [123][145][246][356]-[124][135][236][456]
 =(a-b)(c-d)(e-f)(abcdef-1),
 \qquad J_4=81R^2/16.
\]
Thus this is exactly the common conic locus. There the six-line
surface is the Kummer surface of the genus-two Jacobian and its
partner carries the extended $H\oplus E_8(-1)\oplus E_7(-1)$
polarization by \cite[Corollaries~5.9--5.10]{CMS} on the stated
smooth locus. Outside this locus the given arrangement does not
yield that construction. This leaves open other Kummer models on
special fibres.

\subsection{Multiplicities and the alternate elliptic fibrations}
For $A$ quadratic and $\gcd(A,B)=1$, a root of $A$ of multiplicity
$m$ gives $I_{2m}$ on $X$ and $I_m$ on $Y$. A root of $\mathcal S$
of multiplicity $n$ gives $I_n$ on $X$ and $I_{2n}$ on $Y$.
Indeed the Weierstrass discriminants are $16A^2\mathcal S$ and
$256 A\mathcal S^2$. For $Y$ the cubic discriminant is
$16A\mathcal S^2$ as in \cite[(3.20)]{CMS}. Multiplication by
$16$ converts it to the Weierstrass convention. The respective $c_4$ are
$16(B^2-3A)$ and $16(4B^2-3\mathcal S)$, nonzero at the indicated
roots. At infinity the valuations of $c_4$ are two, and those of
the discriminants are fourteen and ten by homogenizing in degrees
eight and twenty-four. The equations are minimal since the
$c_4$ valuations are less than four. The Kodaira table
\cite[\S4]{SS} gives $I_8^*$ and $I_4^*$ respectively.

The following table gives the generic multiplicities of roots
of $(A,\mathcal S)$ in the seven families of \cite{SL}, and the
corresponding finite fibres on $X$. A superscript on a partition
denotes repetition.
\[
\begin{array}{l|cc|l}
 &A&\mathcal S& X\ \text{at finite points}\\ \hline
 \mathrm{VIII}\text{-}6&1^2&2,1^4&3I_2+4I_1\\
 \text{five type VII lines}&2&2,1^4&I_4+I_2+4I_1\\
 \mathrm{IX}\text{-}6&2&1^6&I_4+6I_1\\
 \mathrm{N16}&1^2&3,1^3&2I_2+I_3+3I_1
\end{array}
\]
Here are details for checking genericity. A binomial factor gives
one triple, hence $\disc A=0$ by \cite[(2.37)]{CMS}, since one
minor vanishes. A pair of equal factors forces a repeated Satake
root. Indeed if $(e,f)=\lambda(c,d)$ then $r_2=r_3$ by the displayed
matrix. Reordering pairs preserves the multiplicities by
\cite[Lemma~2.17]{CMS}. The opposite bounds and coprimality are
open conditions. For the seven input substitutions they are
certified at the following points. Write the five type VII rows
as $T_n(2,1)T_n(1,u)^2v^n$ and use $(b_i,c_i)=(1,u),(1,u),(2,1)$.
The witnesses below are all taken at the original parameter $x=1/10$
after homogeneity.
\begin{center}
\begin{tabular}{lrr}\toprule
 Line & $u$ & $v$\\\midrule
VII-14a & $100/10201$ & $10201/98494$\\
VII-14b & $-64/9153$ & $3051/36100$\\
VII-2a & $200/361$ & $361/19404$\\
VII-2b & $2401/2880$ & $36/1859$\\
VII-34 & $8400/177241$ & $177241/57183844$\\
\bottomrule
\end{tabular}
\end{center}
For IX-6 use $(b_1,1),(b_2,1),(2,1)$ with
$b_1=(2x^5+12x^4-2x^3+5x^2+1)/(x(x^2-x+1)^2)$,
$b_2=-(2x^4-4x^3-6x^2+8x-1)/(x^2-x+1)^2$,
$z=(b_1+b_2)^{-2}$. The exact checks in \texttt{satake.py} use
the same test for every row, namely $\deg A=2$, $\gcd(A,B)=1$
and the multiplicities of the six entries of $\mathbf r$ and the
two roots of $A$. These tests are elementary substitutions.

\subsection{The specialization on VIII-6}
Write $B_0=(3-x)(9+x)$. Take the first factor to be $(1-x,1)$
and the remaining two to be $(B_0,9B_0)$. For $z=x/(B_0(x+3)^4)$ we obtain
\[
 \Lambda=\frac{x^2(x-3)(x+1)}{(x+3)^4},\qquad
 \Lambda-1=-\frac{(2x+3)(7x^2+18x+27)}{(x+3)^4}.
\]
All three zeros pass \eqref{open}. Indeed for the critical product
test the two mixed choices of the last pair give
$9(x+1)/(x+3)^2,(5x+9)/(x+3)^2$ for one minus the product.
The products of the two same-sign tests give
$9(5x-3)^2/(x+3)^4,(13x+9)^2/(x+3)^4$.
This gives explicit smooth conic examples, including $x=-3/2$.

At $x=9/7$ homogeneity gives the N16 factors of Corollary~\ref{C}.
With $d_1=d_2=1$, $d_3=-1/60000$, choose
\[
 a=16,\ b=-12,\ c=24+14\sqrt6,\ d=24-14\sqrt6,\quad
 (e,f)=-(c,d)/60000.
\]
Dividing the Satake coordinates by $98/625$ gives
$-8,-8,-8,-5+6\sqrt6,-5-6\sqrt6,34$.
In this scale
\[
 B=t^3-\tfrac{915}2t-5173,\qquad
 A=\tfrac{81}{16}(8281t^2+185596t+1157284).
\]
The discriminant of $A$ is nonzero and the resultant of $A,B$
is $1275682404847718390625/16$. Thus the multiplicity test applies,
giving the last row and proving Corollary~\ref{C}. On $Y$ we obtain
$I_4^*+I_6+3I_2+2I_1$. Each trivial lattice has rank eighteen by
counting fibre components. Consequently if the Picard number is
twenty as in the CM calculation of \cite{II}, both alternate
fibrations have Mordell--Weil rank two by Shioda--Tate.

\subsection{Which part of the string correspondence is determined?}
In the Narain lattice $H^2\oplus E_8(-1)^2$, the orthogonal complement
of the two $E_7(-1)$ blocks is $L$ of signature $(2,4)$.
The type IV domain consists of complex lines $[\omega]$ with
$(\omega,\omega)=0$ and $(\omega,\bar\omega)>0$, with a choice
of component. The period of the $M$-polarized partner maps to the
arithmetic quotient in \cite[Theorems~4.11, 4.17]{CMS}. Thus
\eqref{matrix}--\eqref{models} give the invariant coordinates
$[J_2:J_3:J_4:J_5:J_6]$ for the locus of eight-dimensional
F-theory/heterotic duality with two Wilson-line parameters studied
there. In particular the N16 sextic describes a collision of three
simple roots of the alternate discriminant, away from the conic
divisor. The finite reducible fibres in that model supply
$A_2\oplus A_1^2$, and the fibre at infinity supplies $D_{12}$.
These are root lattices of components disjoint from the section.
Assigning a full spectrum, a global gauge group or a specific
Wilson-line vector would require additional data. The map to
moduli uses the partner $X$. The determinant in Theorem~\ref{A}
already prevents the same primitive rank-six marking on very general
$S$.
\input{embedding}
\input{cover}
\input{indices}
\input{profiles}
\section{Scope and further directions}
The index calculation applies in the very general four-parameter
family. At a Picard-number-twenty specialization where a degree-two
arrow remains defined, Section~\ref{sec:cover} bounds its pullback
index to $1,2,4$. The corresponding target-to-source determinant
ratios are $1/4,1,4$ by Section~\ref{sec:partner}. Theorem~\ref{markedimage} selects among
them for the marked intermediate covers. A further question is whether
the remaining five nonzero torsor classes per pencil admit simple
models of the same trinomial form. The norm criterion of
Proposition~\ref{norm} also applies when extra sections appear,
but its evaluation then requires the full norm image.

\section*{Code and reproducibility}
The complete R10 archive, including the manuscript sources, code, input data and reference outputs, is deposited at \href{https://doi.org/10.5281/zenodo.25706167}{DOI 10.5281/zenodo.25706167}. The material for this study is in \path{Code/VII/}. The principal entry points are \path{Code/VII/embedding_check.py}, \path{Code/VII/indices_R7.py}, \path{Code/VII/profiles8.py}, \path{Code/VII/satake.py}. The archive README and \path{Code/check_R10.sh} describe the cross-paper checks. Finite computational checks do not by themselves prove the geometric or motivic assertions.
The versioned public equation catalogue, including proof locations and status, is available in the \href{https://github.com/sapinedamo/supercongruences-atlas/tree/7eef4391721ea52598e247036ce3455978398a38/catalog/seven-lines/evaluations}{Supercongruences Atlas (Seven Lines)}. The DOI archive supplies the remaining study-specific materials.

The \href{https://github.com/sapinedamo/supercongruences-atlas/tree/6daf5c1e544eb00b7dfa8d9a7533da76f64933b3/catalog/seven-lines}{Seven Lines grid in the Supercongruences Atlas} records numerical values on the original real branches. The geometric tests here use the exact parameters and the chosen marking.

Run \texttt{python satake.py} with SymPy 1.14 and
\texttt{python embedding\_check.py} with Python 3.12 and assertions
enabled. The first script checks the coefficients of the Satake sextic
used here, the seven witnesses, N16, the algebraic maps and the matching counts. The
second checks primitive embedding witnesses, parity and a finite
count. The geometric and descent arguments are independent of
numerical approximation.
\section*{Provenance}
The author order follows the proposed collaboration. OpenAI tools
assisted with the arguments, writing and symbolic checks. These
drafts await review by both authors. The classical isogenies,
their moduli interpretation and the individual six-line base change
are credited above. We make no assertion of absolute priority.

\end{document}

%% file: embedding.tex
\section{When can the covering surface itself carry the lattice \texorpdfstring{$M$}{M}?}\label{sec:emb}
Here we ask for a primitive copy of $M=H\oplus E_7(-1)^2$ in
$\operatorname{NS}(S)$. This asks about the existence of a lattice
marking. It neither specifies a chamber nor identifies a particular
fibration or the partner $X$ of $Y$. For the geometric applications in
this section we state the transcendental lattices as inputs. The
embedding tests themselves are independent of their derivation.

Write $L=H^2\oplus\langle-2,-2\rangle$, with hyperbolic pairs
$e_i,f_i$ and orthogonal roots $r,s$. For $\operatorname{rank} T(S)\le6$
the condition is equivalent to a primitive embedding $T(S)\hookrightarrow L$.
Indeed, embed each $E_7(-1)$ as the orthogonal complement of a root
in a different $E_8(-1)$ in the K3 lattice. This gives $M^\perp=L$.
Both $M$ and $T(S)$ have unique primitive embeddings in the K3
lattice up to integral isometry by \cite[Theorem~1.14.4]{NikEmbed}.
In each case the complement is indefinite of rank at least the
length of the discriminant group plus two. Applying uniqueness first to
$M$ and in the reverse implication to $T(S)$ proves the equivalence.

\begin{proposition}\label{prop:embambient}
With the respective lattice inputs of \cite[Theorem~5.1]{III}, the
very general ambient, type VIII and type IX covers do not admit the
marking. The type VII lattice admits it, as does every primitive
sublattice of that lattice. Every complex K3 surface of Picard number
twenty admits the marking.
\end{proposition}
\begin{proof}
The ambient input has rank six and absolute determinant $64$, while
$|\det L|=4$. For either rank-five input a primitive realization would
be $v^\perp$ for a primitive negative vector $v$ of $L$. Put
$m=-v^2$, $d_v=\gcd(v,L)$. The determinant is $4m/d_v^2$, by the
index $[L:\mathbb Zv\oplus v^\perp]=m/d_v$. The two inputs are
$H\oplus H(4)\oplus\langle-4\rangle$ and
$H\oplus H(2)\oplus\langle-8\rangle$, of absolute determinants $64$
and $32$. In either case $v/d_v$ defines an isotropic element in
$L^\vee/L$ since $m/d_v^2$ is even. Its discriminant form
$\langle-1/2,-1/2\rangle$ is anisotropic, so $d_v=1$.
Choose $x\in L$ with $(v,x)=1$. Then $u=r-(r,v)x$ is in $v^\perp$
and $u\equiv r\bmod 2L$. Hence $u/2$ gives a class of order two
in the discriminant group of $v^\perp$, of norm $-1/2\bmod\mathbb Z$.
Every element killed by two in the two candidate groups has integral
norm by their displayed forms, a contradiction.

The type VII lattice $H\oplus\langle-4,8\rangle$ embeds by the first
hyperbolic plane together with $r+s,e_2+4f_2$. The embedding is
primitive by inspection of the coordinates. Finally every even
rank-two lattice of Gram matrix
$\left(\begin{smallmatrix}2a&b\\b&2c\end{smallmatrix}\right)$ embeds
primitively by $e_1+af_1,e_2+cf_2+bf_1$.
\end{proof}

\subsection{A criterion for all the marked rational rays}
Write $Q(x)=x^2/2$. Consider an abstract lattice $T$ with basis
$E,B,A$ and Gram matrix
\begin{equation}\label{eq:embgram}
 \begin{pmatrix}0&0&d\\0&2P&J\\d&J&2R\end{pmatrix},
 \qquad d,P>0,\qquad P,J,R\in 2\mathbb Z .
\end{equation}
These hypotheses hold for the affine rays of \cite[Theorem~7.1]{III}
since the four middle coordinates have even sum in the marking.
The symbol $J$ in this section denotes a pairing.
Set $q(y,w)=Py^2+Jyw+Rw^2$.

\begin{theorem}\label{thm:embtest}
A primitive embedding $T\hookrightarrow L$ exists precisely when
both of the following tests pass.
\begin{enumerate}
\item No prime $p\equiv3\pmod4$ divides $\gcd(d,P,J,R)$.
\item For one $w\in\{1,2,4\}$ there is an integer $y$ coprime to $w$
with
\[
 q(y,w)\equiv-2\pmod{\gcd(8,dw)}.
\]
It suffices to test $y$ modulo eight.
\end{enumerate}
\end{theorem}
\begin{proof}
A prime as in the first obstruction would give a totally isotropic
three-plane in $L/pL$ by primitivity. A split six-dimensional form
has determinant $-1$ up to squares, while $L$ has determinant $4$
and $-1$ is nonsquare at $p$.

For the second test, $w=1$ suffices automatically when $4\nmid d$.
Assume $4\mid d$. In a primitive embedding the vector $E$ has
divisibility one by anisotropy of the discriminant form. It can be
completed to a hyperbolic pair by adjusting a vector pairing to one
by a multiple of $E$. The complement $K$ is isometric to
$H\oplus\langle-2,-2\rangle$ by \cite[Corollary~1.13.3]{NikEmbed},
since its signature and discriminant form agree and its rank is four.
Write $B=bE+x$, $A=aE+dF+z$, with $F$ the second member of the
pair and $x,z\in K$. The reductions of $x,z$ are independent
modulo two and span a plane on which $Q$ is zero modulo two.
Its projection to $H/2H$ has dimension one. Indeed the alternating
pairing there is nondegenerate, and in the root coordinates alone
the zero set of $Q\bmod 2$ is just the line spanned by $(1,1)$.

Choose one coordinate of this projected hyperbolic plane which is
nonzero on the image. If it is odd on $x$, choose $w=1$ and solve
for $y$ so the coordinate of $yx+wz$ vanishes modulo four.
Otherwise it is odd on $z$, and we take $y=1$ and $w=2$ or $4$
to do the same. The other hyperbolic coordinate is even by the
one-dimensional projection. Independence forces both root coordinates
to be odd, so $Q(yx+wz)\equiv-2\bmod8$. This differs from $q(y,w)$
by a multiple of $dw$, as required.

Conversely choose $w,y$ passing the second test. At each odd prime
$p\mid d$ with $p\equiv3\bmod4$, the polynomial $q(Y,w)$ is
nonzero modulo $p$ by the first test, and has degree at most two.
Adjust $y$ simultaneously by the Chinese remainder theorem, preserving
its class modulo eight, to avoid every such root. There exist integers
$a,b$ with
\[
 a^2+b^2\equiv-q(y,w)\pmod{dw},\qquad \gcd(a,b,dw)=1 .
\]
Indeed at an odd prime a nonzero value is a sum of two squares
over the residue field by intersecting two sets of size $(p+1)/2$.
For the value zero at a split prime use a square root of $-1$ and
one. These are smooth solutions and lift to every required power.
At two take both entries odd. For modulus at most eight use $1,1$,
and above eight take $b=1$ and use that every $2$-adic unit
congruent to one modulo eight is a square.

Now $Z=yB+wA+hE$ with $h=(-a^2-b^2-q(y,w))/(dw)$ has
$Q(Z)=-a^2-b^2$. As $\gcd(y,w)=1$, complete $E,Z$ to a basis
$E,D,Z$ of $T$. An embedding is given by
\[
 E\mapsto e_1,\qquad D\mapsto (E,D)f_1+e_2+Q(D)f_2,\qquad
 Z\mapsto dwf_1+(D,Z)f_2+ar+bs .
\]
The pairings agree, and the maximal minors include $dw,a,b$ up to
sign, so the embedding is primitive.
\end{proof}

\begin{corollary}\label{cor:embseven}
With the input of \cite[Corollary~7.2]{III}, every one of the
seven regular modular lines admits the marking at every regular fibre.
The marking also exists on all constant-phase curves
$q_1=q_2=\exp(-2\pi i/d)$, $q_3=1$ of that calculation, for $d\ge3$.
It fails at the non-CM points of some three-phase curves.
\end{corollary}
\begin{proof}
Here are witnesses for $w=1$ in the proof, with $D=B$.
\[
\begin{array}{l|rrrr|rrr}
 &d&P&J&R&y&a&b\\ \hline
\mathrm{VIII}\text{-}6 &6&4&0&-6&-1&1&1\\
\mathrm{VII}\text{-}14a &1&28&40&14&0&0&0\\
\mathrm{VII}\text{-}14b &2&28&16&2&0&1&1\\
\mathrm{VII}\text{-}2a &4&4&0&-2&0&1&1\\
\mathrm{VII}\text{-}2b &6&4&0&-2&0&1&1\\
\mathrm{VII}\text{-}34 &1&34&0&0&0&0&0\\
\mathrm{IX}\text{-}6 &3&12&12&2&0&1&0
\end{array}
\]
The two-equal-phase family uses the VII-2a row with arbitrary $d$.
At CM use the rank-two case. In contrast, take phases
$(1/8,1/4,1/4)$ with $q_j=\exp(-2\pi i r_j)$ and varying $q_v$.
The marked direction $(2,0,0,0)$ and lift $(1,-1,-2,-2)$ give
$(d,P,J,R)=(8,4,4,-8)$. Here $q(y,w)$ is divisible by four
for every pair, so the second test fails. This illustrates the
distinction between the marking of a generic curve and that of its
CM fibres.
\end{proof}

\subsection{A parity law for the full three-phase family}
For every marked ray in \cite[Theorem~7.1]{III} the odd-prime
test is automatic. The lattice already sits primitively in the
rank-six moving lattice $H\oplus H(2)\oplus\langle-4,-4\rangle$
of determinant $64$. Reduction at an odd prime congruent to three
modulo four gives the same nonsplit obstruction as in the necessity
part of Theorem~\ref{thm:embtest}.

\begin{corollary}\label{cor:embparity}
Take three fixed phases $r_i=h_i/d$ in $[0,1/3]$, with at most
one zero and least common denominator $d$. Vary $q_v$ on the ray
$q_i=\exp(-2\pi i r_i)$ of \cite[Theorem~7.1]{III}.
Assuming its integral marking, the non-CM fibres admit a primitive
copy of $M$ exactly when $4\nmid d$ or at least two of the $h_i$
are odd. Among ordered rational triples in this box of denominator
at most $D$, the proportion failing the test tends to $1/10$.
This counts parameters, before any identification of surfaces.
\end{corollary}
\begin{proof}
The middle direction is $(2,0,0,0)$ and the integral lift is
$(c,-h_1,-h_2,-h_3)$ with $c\equiv\sum h_i\bmod 2$.
Thus $P=4$, $J=4c$ and
$q(y,w)=(2y+cw)^2-w^2\sum h_i^2$.
When $4\mid d$, even $w$ fails modulo four. For $w=1$ and just
one odd numerator the expression vanishes modulo four.
For three odd numerators it is $-2$ modulo eight. For two odd
numerators choose $y$ so that $2y+c$ equals the even numerator
modulo four. This exhausts the possibilities by minimality of $d$.

For the count first take the full box $0\le h_i\le d/3$,
discarding the tuples with two zeros at a cost $O(D^2)$.
M\"obius inversion on the common divisor of $(d,h_1,h_2,h_3)$ gives
$D^4/(108\zeta(4))+O(D^3)$ primitive tuples, since the unrestricted
count is $\sum_{d\le D}(d/3+O(1))^3$.
For failures restrict to multiples of four and the three parity
patterns out of eight with just one odd entry. Only odd common
divisors are possible, and division by one preserves both restrictions.
The leading coefficient therefore becomes
\[
 \frac{1}{108}\cdot\frac14\cdot\frac38
 \cdot\frac{1}{(1-2^{-4})\zeta(4)}.
\]
Both inversion errors are $O(D^3)$ by convergence of
$\sum_{k\ge1} k^{-3}$. Taking the ratio proves the assertion.
\end{proof}

%% file: cover.tex
\section{All matchings in one diagonal cover}\label{sec:matching}
The three intermediate covers belong to a larger finite diagram.
Let $l_1,\ldots,l_{2n}$ be nonzero pairwise nonproportional linear
forms spanning the dual of $\C^n$, with $n\ge3$.
Define $U$ in $\PP^{2n-1}$ by imposing
on the squares $w_j^2$ the $n$ linear relations among the $l_j$.
Write $Y_n$ for the double cover of $\PP^{n-1}$ branched in their
union. The diagonal construction and its even-sign quotient are
classical, see \cite[(10.31)]{Dol} and the six-line model of
\cite[p.~1202]{GS}. We work at the level of function fields
when the arrangement is special.

\begin{proposition}\label{prop:matching}
The even-sign cover $U\dashrightarrow Y_n$ has degree $2^{2n-2}$.
Every perfect matching of the $2n$ forms selects an intermediate
field of degree $2^{n-1}$ over $\C(Y_n)$.
For $n=3$ and a general six-line configuration, the $35$ degree-four
subfields consist of the $15$ matched fields and $20$ triangle fields.
All matched fields arise from \eqref{torus}, and each of the
$15$ degree-two subfields is an intermediate $Z_k$ of three
such matchings.
\end{proposition}
\begin{proof}
Over the rational function field of the plane or projective space,
adjoin $\sqrt{l_i/l_{2n}}$ for $i<2n$. Their square classes are
independent by valuations on $l_i=0$. This gives the function field
of $U$, since on $w_{2n}\ne0$ the coordinates are precisely these
roots. The finite preimage under coordinate squaring is a complete
intersection of pure dimension $n-1$, so no additional component
lies over a proper subset. It is generically reduced by the field
calculation, hence reduced since a complete intersection has no
embedded components. The even sign changes modulo simultaneous
sign give the asserted degree. Their character group is
\[
 \mathcal D=\{v\in\mathbb F_2^{2n}:\textstyle\sum_i v_i=0\}/
                 \langle(1,\ldots,1)\rangle .
\]
Indeed the product character cuts out $Y_n$, so supports differing
by complementation define the same character over $Y_n$. For a pair
$\{i,j\}$ the corresponding root can be taken as $w_i/w_j$.
A partition into pairs gives $n$ vectors whose only relation is the
sum. This proves the degree assertion.

For $n=3$ each nonzero character has a unique two-element
representative. Two distinct pairs generate a plane. If they are
disjoint the third nonzero vector is the complementary pair.
If they intersect the three pairs are the edges of a triangle.
There are $6!/(2^3 3!)=15$ matchings and $\binom63=20$ triangles.
A fixed pair lies in three matchings by pairing the other four
labels. For each matching the three pair intersections are
noncollinear on a dense open by Section~\ref{sec:elliptic} and
there are only finitely many matchings. Choose its cyclic frame
\eqref{six}. Then $D_i$ differs from the product of the two
corresponding forms by a square. Formula \eqref{fields} identifies
the pair and matching fields with $Z_i$ and $S$. These counts refer
to subfields over the labelled double plane.
\end{proof}

In general linear position $U$ is smooth. The Jacobian criterion
reduces to independence of the forms vanishing at a given point,
since a singularity is a linear relation supported on the
coordinates with $w_j=0$. Adjunction gives $K_U=0$ and the
complete-intersection cohomology sequence gives
$H^j(U,\mathcal O_U)=0$ for $0<j<n-1$.
The even signs preserve the residue form by their determinant.
For six general lines this gives a single K3 surface dominating
all thirty-five marked surfaces. Their quotient resolutions are
K3 by successive symplectic involutions.

\begin{theorem}\label{thm:cycle}
Let $n\ge4$ and suppose the $2n$ forms have a cyclic presentation
$U_i-\lambda_i^\pm U_{i+1}$ with all coefficients nonzero,
distinct in each pair and
$\prod_i\lambda_i^{\epsilon_i}\ne1$ for every choice of signs.
The configuration determines its matching and cyclic adjacency
uniquely up to dihedral relabelling. The matched field is the
function field of $\prod_i x_i=1$, where $x_i=t_i+b_i+c_i/t_i$ with
$b_i=(\lambda_i^++\lambda_i^-)/2$ and
$c_i=(\lambda_i^+-\lambda_i^-)^2/16$.
The diagonal complete intersection is singular in every such case.
\end{theorem}
\begin{proof}
A four-element set of columns is dependent precisely if it consists
of two adjacent complete pairs. To prove this, draw their supports
on the cycle of coordinate positions. In a path component a single
edge at an end forces its coefficient to vanish by the endpoint
coordinate. A path with at most one doubled edge therefore supports
no relation, by removing single ends and using independence of the
doubled edge. Two doubled edges in a connected component of four
columns must be adjacent, and then the four lie in three coordinates.
The only possible full cycle is four single edges for $n=4$,
whose determinant is nonzero by the product hypothesis. This
proves the assertion. The nonempty intersections of distinct
dependent four-sets now recover exactly the pairs. Their adjacent
unions recover the cycle. In particular the matching is intrinsic.
Setting $x_i=U_i/U_{i+1}$ gives the torus description by the same
square classes as in \eqref{fields}. Two adjacent doubled edges
give four hyperplanes vanishing on a coordinate subspace
$\PP^{n-4}$. Their dependence makes $U$ singular over it by the
Jacobian criterion above.
\end{proof}

Consequently the cyclic construction for $E(n,2n)$ encounters a
special arrangement as soon as $n\ge4$. The function-field argument
requires neither smoothness of the diagonal cover nor a crepant
resolution. No identification of all periods at this degeneration
follows from the field degree alone.

%% file: indices.tex
\subsection{Resolving the intermediate indices by a boundary fibre}\label{sec:boundary}
The degree-four quotient alone cannot tell which double cover carries an index two. Deforming a factor reversed by the involution gives a triple collision in the quotient pencil. This detects a parity in the integral marking.

We use \cite[Theorem 6.1 and the binomial charts]{III} and the moving-lattice comparison of \cite[Proposition 3.1]{XI}. In $M=\Z^6$ use coordinates $(X,T,W)$ with square $2D(T)-2XW$ and $D(T)=T_0^2-\sum_{\ell=1}^3T_\ell^2$. Take
\[
 \Lambda_S=\{\textstyle\sum_{\ell=0}^3 T_\ell\equiv0\pmod2\},\qquad
 \Lambda_Y=\{X\equiv W\pmod2\},
\]
where $Y$ enters by $\phi^*/2$. For the quotient $\pi_k$ by simultaneous inversion in slots $i,j$ put $L_k=\pi_k^*T(Z_k)$ on the very general fibre.

\begin{lemma}\label{lem:onezero}
On the very general binomial divisor $a_i^-=0$ with $i\ne k$, one has
\[
  D(S)=32,\qquad D(Z_k)=64,\qquad
  [T(S):\pi_k^*T(Z_k)]=8 .
\]
\end{lemma}
\begin{proof}
Take the branch reached from $0<u_i<1/4$ at small positive product parameter. The period lies on $T_i=0$ and sweeps an open subset of this section by the boundary Jacobian in \cite{III}. The very general transcendental lattice is the primitive intersection with that hyperplane. Its middle three coordinates have even sum, of index two in a diagonal lattice of absolute determinant eight. The outside coordinates give a unimodular plane. This proves the first value and the rank is five.

In the quartic of \eqref{EE} the branch points now read $0,a,s/c,s/d$ with $acd\ne0$ and $c\ne d$. The surface is rational by the conic argument following \eqref{EE}. The singular fibres away from zero are three transverse pairs over $ac,ad,\infty$, each giving $I_2$. Near zero, after constant rescaling the equation is
\[
 h_0^2=x(x-a)(x-s/c)(x-s/d).
\]
Put $s=r^2$, $x=r^2y$, $h_0=r^3h_1$. Homogenizing gives a smooth double cover at the origin with distinct branch points $0,1/c,1/d,\infty$. The involution over $r\mapsto-r$ acts by $h_1\mapsto-h_1$. Its quotient has four ordinary double points, locally the quotient of two parameters by simultaneous negation. Away from them the rational central quotient component has multiplicity two since $s=r^2$. Each resolution adds one component of multiplicity one meeting it transversally, as seen on $AC=B^2$ with $A=r^2$. The fibre intersection equations give self-intersection $-2$ for the central component as well. This is $I_0^*$.

The root lattice is $D_4\oplus A_1^3$, of rank seven and determinant $32$. The rational elliptic surface has section rank $10-2-7=1$. The two branch values from slot $k$ are distinct smooth values on the open divisor in use. The base change has Picard number seventeen by the rational correspondence with $S$ and hence section rank $17-2-14=1$. Lemma~\ref{descent} gives $2\cdot32=64$. The square of the required index is $2^5\cdot64/32=64$.
\end{proof}

\begin{theorem}\label{markedimage}
In the indicated marking, writing $e_\ell$ for the middle coordinate vectors, one has
\[
 L_k=2M+\Z(0,e_0+e_k,0).
\]
At a smooth marked specialization the image is the intersection of this lattice with the rational transcendental space of the specialization. This also holds on the binomial charts with simultaneous resolution.
\end{theorem}
\begin{proof}
Push-pull gives $2\Lambda_S\subset L_k$, and composition gives $2\Lambda_Y\subset L_k$. Their sum is $2M$ since the two parity conditions are independent. By Theorem~\ref{A}, $[M:L_k]=2\cdot16=32$. Thus $L_k/2M$ is a line over $\mathbb F_2$, with unique nonzero vector $g$. It is preserved by the cusp translations and nodal reflection of \cite{III}. Indeed the quotient by the specified pair of inversions is defined without ordering either pair of roots, so these loops act on its graph. Translation by $e_0+e_\ell$ adds $X(e_0+e_\ell)$ to the middle part. Since $g$ is fixed, $X=0$ modulo two. Reflection in $(1,0,1)$ interchanges the outside coordinates up to sign, giving $W=0$ as well.

In a smooth proper K3 family the persistent divisor spans have primitive orthogonal complements, constant as integral local systems in a contractible chart. The graph identifies the rational complements up to the degree pairing. Extra algebraic classes at a point cut out the transcendental spaces by orthogonality. A rational Hodge similitude identifies these smaller spaces by the Lefschetz theorem on $(1,1)$ classes. Taking inverse images and intersecting with the integral source proves the stated intersection rule without saturating the image.

At $a_i^-=0$ use the simultaneous charts of \cite{III} on the cover. On the quartic side the central double cover has a $D_4$ point (three distinct tangents), the other crossings are $A_1$, and base change by slot $k$ is unramified there. Use simultaneous resolution over a transverse disc after finite base change as in Section~\ref{sec:partner}. The minimal resolutions have precisely the fibres of Lemma~\ref{lem:onezero}. The closure of the graph specializes to the graph with multiplicity one over the dense open where the quotient formula is regular and the models are smooth. Any further surface component projects into curves or points on at least one side. It acts trivially between transcendental spaces by factoring through divisor classes or by transposition. Thus the transported map on the smaller spaces agrees with the geometric map. A finite base change for resolution leaves each fibre lattice unchanged.

If the binomial occurs in the unchanged slot $k$, the base change ramifies at infinity. Write $\xi=1/x$, $\tau=1/s$. Near their common zero the quartic is $h^2=(\xi-c\tau)(\xi-d\tau)$ up to a unit with $c\ne d$. After $\tau=r^2$, completing the square gives $UV=r^4$ up to a nonzero factor. This is an $A_3$ point. The other branch value is smooth when the critical products avoid it. Coincident nonzero critical products give disjoint crossings since the two constant sections are distinct. The same simultaneous resolution and graph argument therefore covers this chart too.

Now $M_i=M\cap\{T_i=0\}$ has rank five and $\Lambda_S\cap M_i$ has index two in it. If $g_i=1$, the intersection $L_k\cap M_i$ is $2M_i$, giving index sixteen in the covering lattice there. If $g_i=0$, a lift can be corrected by an even vector to lie in $M_i$, giving index eight. Lemma~\ref{lem:onezero} forces $g_i=0$. Interchanging $i,j$ gives $g_j=0$ in the same chamber. Even sum and nonvanishing force $g=e_0+e_k$.
\end{proof}

\begin{corollary}\label{idxcm}
At N16, for all three labelled towers $S\dashrightarrow Z_k\dashrightarrow Y\dashrightarrow X$, the pullback indices in order are $(2,1,2)$ and $T(Z_k)=\langle72,4\rangle$ up to isometry.
\end{corollary}
\begin{proof}
The period computation of \cite{III} gives the rational plane with basis
\[
 v=(6,(0,-2,-1,-1),-4),\qquad w=(0,(1,0,0,0),0).
\]
The coordinates $T_2,T_0$ force integral coefficients for an integral vector in this plane. The lattices of $S,Y$ are respectively $\langle v,2w\rangle_{\Z}$ and $\langle v,w\rangle_{\Z}$ in these coordinates. The only nonzero parity on the first is $e_2+e_3$, different from every $e_0+e_k$. Each intermediate image equals $\langle 2v,2w\rangle_{\Z}=2T(Y)$ in the marking. Dividing its form by two gives the asserted diagonal entries. The determinants of $Y,X$ are both $72$ by the marked comparison of XI, giving last index $\sqrt{2^2\cdot72/72}=2$.
\end{proof}

\paragraph{Check at the very general points of the seven rays.}
The entries are independent of $k$. The index pair refers to the first two arrows.
\[
\begin{array}{lrrrr}
 &D(S)&D(Y)&D(Z_k)&\text{indices}\\ \hline
\mathrm{VIII}\!-\!6&288&288&576&(4,2)\\
\mathrm{VII}\!-\!14a&56&56&112&(4,2)\\
\mathrm{VII}\!-\!14b&224&224&448&(4,2)\\
\mathrm{VII}\!-\!2a&128&128&256&(4,2)\\
\mathrm{VII}\!-\!2b&288&288&576&(4,2)\\
\mathrm{VII}\!-\!34&68&272&544&(8,2)\\
\mathrm{IX}\!-\!6&216&216&432&(4,2)
\end{array}
\]
For the marked line $t=a+bu$ of \cite{III} take the three coefficient columns of $(1,t,D(t))$ in $1,u,u^2$, and normalize three independent rows to the identity by right multiplication. Call the resulting matrix $C$. The integral parameters are the dual of the row lattice of $C$ since precisely the six row pairings must be integral. Clear denominators and use Hermite normal form for this row lattice. In the resulting basis enumerate the eight parameter residues modulo two. Keep the even-sum residues for $S$, equal outside parities for $Y$, and the two allowed middle patterns with even ends for $L_k$. Adjoin twice the basis to the retained lifts. The indices follow from the chain $T(S)\supseteq L_k\cap T(S)_\Q\supseteq2T(Y)$, and the middle determinant uses half the restricted pairing. The supplement \texttt{indices\_R7.py} performs these operations including the two- and five-dimensional checks.

%% file: profiles.tex
\subsection{Every specialization profile on the seven marked rays}\label{sec:profiles}
The intermediate image gives a finite test even at a point where
the transcendental rank drops. It matters here that one takes the
saturation in the ambient lattice before reducing modulo two.
We number the indices by arrows from left to right in
$S\dashrightarrow Z_k\dashrightarrow Y\dashrightarrow X$, always
taking the index of the pullback in the lattice of the source.

\begin{theorem}\label{profileformula}
Use the marking of Theorem~\ref{markedimage} and
\cite[Proposition 3.1]{XI} at a regular specialization where the
tower and its marked comparison persist. Let $P\subset M_\Q$ be
the common rational transcendental space of rank $r$. Put
$A=P\cap M$ and let $H$ be its image in $M/2M$. On $H$ define
\[
 s=\sum_{i=0}^3 T_i,\qquad y=X+W,\qquad d=X+s .
\]
Write $\epsilon_s,\epsilon_y$ for the ranks of $s,y$,
$\epsilon_d$ for the rank of $d$ restricted to $\ker(y|_H)$,
and $\epsilon_k$ for the indicator that
$g_k=(0,e_0+e_k,0)$ belongs to $H$. Then the three indices are
\[
 \boxed{\left(2^{r-\epsilon_s-\epsilon_k},
               2^{\epsilon_k+\epsilon_y},2^{\epsilon_d}\right)} .
\]
The formula on the right also holds as a lattice computation
for any rational subspace $P$, irrespective of whether it occurs
as a period specialization.
\end{theorem}
\begin{proof}
Since $P$ is rational, $A$ has rank $r$ and $A\cap2M=2A$.
Thus $A/2A=H$ has dimension $r$. Put $S_A=A\cap\Lambda_S$,
$Y_A=A\cap\Lambda_Y$, $X_A=A\cap\Lambda_X$ and $Z_A=A\cap L_k$.
In the coordinates of \cite{XI} the comparison for $Y$ uses
$\phi^*/2$. Consequently the images in the first lattice are
\[
              S_A\supseteq Z_A\supseteq 2Y_A\supseteq 2X_A .
\]
For $X_A$ one imposes $d=0$ inside $y=0$. The pairing on
$\Lambda_X$ is halved, but this does not multiply the underlying
group a second time. The orders of $S_A/2A$ and $Z_A/2A$ are
$2^{r-\epsilon_s}$ and $2^{\epsilon_k}$ respectively. For the
second equality use $Z_A/2A=H\cap\langle g_k\rangle$.
Also $[2A:2Y_A]=[A:Y_A]=2^{\epsilon_y}$, and
$[2Y_A:2X_A]=[Y_A:X_A]=2^{\epsilon_d}$. Multiplying the two
factors through $2A$ in the middle gives the formula.
\end{proof}

\paragraph{The primitive relation in the correct basis.}
For each lift in \cite{III,XI} write $n(t(u))=C(1,u,u^2)^t$
with the original, unnormalized coefficient columns. Let
$M_0=C\Q^3\cap M$. Choose $E\in\mathrm{GL}_3(\Q)$ so that
$CE$ has columns forming an integral basis of $M_0$. With
$cu^0+bu+au^2=0$ the primitive equation of an imaginary
quadratic $u$, $a>0$, the required primitive row is
\[
             \ell=\operatorname{prim}\bigl((c,b,a)E\bigr).
\]
Here one clears denominators by a positive common multiple and
divides by the positive gcd. In fact in the $CE$ basis the period
has coordinates $E^{-1}(1,u,u^2)^t$. Its rational annihilator
is the line spanned by $\ell$. The smallest rational subspace
containing this period is its transcendental plane by the
Lefschetz theorem on $(1,1)$ classes. Hence $A=CE\ker_{\Z}\ell$.
The functional $\ell:\Z^3\to\Z$ is surjective. If a vector $z$
has $\ell z=2m$, subtract $2m$ times any vector of value one
to obtain an integral kernel vector of the same parity. Therefore
\[
       H=\overline{CE}\,\ker_{\mathbb F_2}\bar\ell .
\]
As $M_0$ is saturated, $\overline{CE}$ is injective.
Using $(c,b,a)$ modulo two before this change of basis can give
the wrong plane.

\begin{corollary}\label{sevenprofiles}
For each of the seven rays the three towers have the same
indices at every marked CM specialization under the hypotheses
of Theorem~\ref{profileformula}. The following entries count
the seven possible nonzero rows $\bar\ell$ for each ray.
Every row occurs in every nonempty open subdomain of regular
marked parameters.
\[
\begin{array}{lrrrrrr}
 & (2,1,2)&(2,2,1)&(2,2,2)&(4,1,2)&(4,2,1)&(4,2,2)\\ \hline
 \mathrm{VIII}\!-\!6 &1&1&4&0&1&0\\
 \mathrm{VII}\!-\!14a&1&2&3&0&0&1\\
 \mathrm{VII}\!-\!14b&1&1&4&0&1&0\\
 \mathrm{VII}\!-\!2a&1&1&4&0&1&0\\
 \mathrm{VII}\!-\!2b&1&1&4&0&1&0\\
 \mathrm{VII}\!-\!34&0&0&0&1&2&4\\
 \mathrm{IX}\!-\!6&1&2&3&0&0&1\\ \hline
 \text{Total}&6&8&22&1&6&6
\end{array}
\]
\end{corollary}
\begin{proof}
The last column of $CE$ can always be taken to be $e_W$.
The next table gives its first two columns, omitting the final
zero coordinate of each. The three-bit words in the last columns
are the restrictions to $M_0/2M_0$ in the resulting basis,
before restricting to a CM plane.
\[
\begin{array}{lccccc}
 &v_1&v_2&s&y&d\\\hline
 \mathrm{VIII}\!-\!6 &(6,0,-2,-1,-1)&(0,1,0,0,0)&010&001&010\\
 \mathrm{VII}\!-\!14a&(1,-2,-1,-1,0)&(0,3,1,1,0)&010&101&110\\
 \mathrm{VII}\!-\!14b&(2,-1,0,0,0)&(0,3,1,1,0)&110&001&110\\
 \mathrm{VII}\!-\!2a &(4,0,-1,-1,0)&(0,1,0,0,0)&010&001&010\\
 \mathrm{VII}\!-\!2b &(6,0,-1,-1,0)&(0,1,0,0,0)&010&001&010\\
 \mathrm{VII}\!-\!34 &(1,0,0,0,0)&(0,6,1,1,0)&000&101&100\\
 \mathrm{IX}\!-\!6 &(3,-1,-1,-1,0)&(0,2,1,0,0)&110&101&010
\end{array}
\]
To check the bases write $t=\alpha+\beta u$. The five
coordinates must satisfy $T-X\alpha\in\Q\beta$, with $W$ free
since $D(\beta)\ne0$. Substitution verifies both columns.
Each displayed pair has a two-row minor of absolute value one,
so the generated lattice is saturated. For example on IX-6
take the $T_1,T_2$ rows, and on VII-14b the $T_0,T_1$ rows.
In each case the four combinations of $v_1,v_2$ modulo two,
with $W=0$, exclude all three $g_k$. Thus $\epsilon_k=0$
even before passing to a plane.

For $\lambda=\bar\ell\ne0$, the first index is four precisely
when $s\in\langle\lambda\rangle$, the second is one precisely
when $y=\lambda$, and the third is one precisely when
$d\in\langle y,\lambda\rangle$. All other entries are two.
In every row $y,d$ are independent. Hence the last test succeeds
exactly at $d,d+y$. In the four rows with $s=d$ one of these
two rows also gives first index four. In the two rows with
$s,y,d$ independent the row giving first index four is distinct
from $y,d,d+y$. On VII-34 the first index is always four.
This gives the table. At N16 the VIII-6 relation is
$1+2u^2=0$ and $(1,0,2)E=(8,0,2)$, so $\lambda=001$ and
the indices recover Corollary~\ref{idxcm}. The occurrence
assertion follows from the count below.
\end{proof}

\paragraph{Which density the table computes.}
Write $(c',b',a')=xE^{-1}$ for a real row $x$. Use any bounded
Jordan measurable region $\mathcal B$ of positive volume in the
open cone $a'>0$, $4a'c'>(b')^2$. For a nonzero parity $\lambda$
the number of primitive rows $\ell\in R\mathcal B$ of that
parity, as $R\to\infty$, is
\[
    \frac{\operatorname{vol}(\mathcal B)}{7\zeta(3)}R^3+o(R^3).
\]
Indeed the common divisor must be odd. M\"obius inversion gives
a sum over odd $m$ with coefficient $\mu(m)$ of the counts
in $(R/m)\mathcal B$ in the same residue class. For each fixed
$m$ the count divided by $R^3$ tends to
$\operatorname{vol}(\mathcal B)/(8m^3)$ by Riemann sums. There
are no contributions for $m>C R$ for a constant depending on
the bounding box, since the residue excludes the origin.
For $m\le C R$ the count is $O_{\mathcal B}((R/m)^3)$ by
that box. Summing the absolutely convergent majorant gives
the constant, using
$\sum_{m\ {\rm odd}}\mu(m)/m^3=8/(7\zeta(3))$.

The inverse row $\ell E^{-1}$ recovers a unique positive-leading
primitive quadratic after scaling and hence a unique upper
half-plane point. The map from the real cone to the upper
half-plane taking this root is continuous and onto. One can
put a small ball $\mathcal B$ over any given regular open set,
proving occurrence there. In this ordering each parity has
density $1/7$, so dividing any row of the table by seven gives
its profile distribution. No such distribution is asserted
for a discriminant bound, an axis or arc restriction, a fixed
field, or classes modulo a modular group. The supplement
\texttt{profiles8.py} checks the forty-nine parity cases in
the saturated bases obtained by \texttt{indices\_R7.py}.